\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\title{Minimizing and maximizing the number of directed 3-cycles in tournament completions}
\author{S\'andor Boz\'oki, Zsombor Sz\'adoczki, Zsuzsanna Jank\'o, Krist\'of \'Abele-Nagy}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Given an oriented graph, we ask how few or how many directed triangles can occur after every missing pair is oriented, without changing the observed arcs. The two extremal problems have different computational complexities. Maximization reduces to minimum-cost flow. The main complexity result is that, given $D$ and a nonnegative integer $K$, deciding whether $D$ has a completion with \emph{at most $K$ directed 3-cycles (triangles)} is NP-complete, even when each vertex is incident with exactly three missing pairs and all observed outdegrees are equal. Computing the minimum is therefore NP-hard. The hardness proof identifies a direct correspondence with induced bipartite subgraphs of cubic graphs. For incomplete ordinal pairwise comparisons, the two optima give sharp bounds on the number of circular triads without requiring a statistical imputation model.
\end{abstract}

\section{Introduction}
A set of head-to-head comparisons need not be complete. Two alternatives may never have been compared, or the available evidence may not establish a strict winner. When each observed comparison gives a strict preference, the data form an oriented graph. Orienting every missing pair gives a tournament. A directed triangle in this tournament records a local violation of transitivity: one alternative beats a second, the second beats a third, and the third beats the first.

We ask for the smallest and largest numbers of directed triangles compatible with the observed arcs. The lower endpoint measures how much ordinal intransitivity is unavoidable, while the upper endpoint measures how much is possible. Neither endpoint predicts a missing outcome. Rather, both are attained by some completion, so no stronger universal bound on the count is justified by the observed directions alone. We show that the upper endpoint is computable in polynomial time, whereas the lower endpoint is NP-hard to compute. The special question of whether the lower endpoint is zero remains polynomial-time solvable.

\paragraph{Scope of the complexity result.}
The threshold $K$ is part of the input. The hardness theorem does not assert hardness for a fixed constant $K$; in particular, $K=0$ is decidable by testing acyclicity. The theorem concerns the decision inequality ``at most $K$'', not the existence of a completion with exactly $K$ triangles. Its restriction is on the graph of missing pairs, and the observed arcs are retained throughout.

\section{Related literature}
\subsection{Circular triads and ordinal consistency}
Kendall and Babington Smith \cite{kendall} introduced the circular-triad count as a basis for assessing consistency in paired comparisons. For complete, tie-free data, the classical normalization compares the observed number of circular triads with the maximum possible on the same number of alternatives. That maximum is attained when the tournament outdegrees are as equal as possible. The degree-counting identity behind that fact also underlies both of our proofs. The difference is that we optimize over only those tournaments that preserve a prescribed set of arcs, so the unconstrained maximum need not be attainable.

Iida \cite{iida} discusses the circular-triad statistic and its use in ordinal consistency testing for pairwise comparison matrices. Harris and McShane \cite{harris} study a different question about the same statistic: how many tournaments have a specified number of circular triads. Enumeration and null distributions characterize counts across tournaments; our extremal questions instead concern the set of completions of one particular observed digraph. In particular, sharp bounds do not on their own supply a null distribution or a significance test.

\subsection{Observed ties and missing strict comparisons}
Ku\l akowski \cite{kulak} extends the Kendall--Babington Smith approach to complete ordinal comparisons with three possible outcomes: preference in either direction or indifference. He represents such data by generalized tournaments, determines the maximum possible number of inconsistent triads, and uses it to normalize a tie-aware inconsistency index. A triad can be inconsistent without forming a strict directed cycle: for example, $u\sim v$ and $v\sim w$ together with $u\succ w$ cannot be represented by a weak order. Our model instead treats a missing pair as an unknown strict orientation and counts only directed cycles. Thus, resolving a tie by leaving the pair free can be useful for sensitivity analysis, but it does not preserve the semantics of observed indifference. Neither of our complexity results automatically extends to the tie-aware objective.

Davidson \cite{davidson} also retains ties as an outcome, but in a probabilistic extension of the Bradley--Terry model. The distinction is that Davidson models the probabilities of the three outcomes, Ku\l akowski measures ordinal inconsistency in the resulting comparisons, and our bounds use no probability model and do not permit ties in the completed tournament.

\subsection{Incomplete pairwise comparisons and tennis rankings}
Boz\'oki, Csat\'o, and Temesi \cite{atp} use incomplete pairwise comparison matrices to construct historical rankings of 25 players who reached the top of the ATP rankings. Their data are based on head-to-head results, and the absence of meetings makes some direct comparisons unavailable. They use the eigenvector and logarithmic least-squares methods to estimate rating vectors. The application illustrates why an unobserved comparison need not amount to a tie, a random omission, or an observed match whose result has been lost: the two players may simply never have met.

Temesi, Sz\'adoczki, and Boz\'oki \cite{wta} extend this line of work to 28 players who reached No.~1 in the WTA rankings, using head-to-head data covering 1973--2022. They compare rankings from logarithmic least squares and the eigenvector method with rankings from the Bradley--Terry model. They also examine ordinally nontransitive triads explicitly. Their analysis distinguishes the triads visible in the original incomplete data from the count obtained after resolving ties and completing the comparison matrix for a consistency test. This distinction motivates our question: rather than choose one completed data set, what are the extreme triad counts over all completions that preserve the observed strict directions?

The two approaches answer different questions. A positive reciprocal comparison matrix can encode the strength of an observed preference, whereas an arc records only its direction. A rating method pools evidence to produce a ranking; an ordinal completion need not be representable by a single ranking and can contain cycles. Also, treating a tied head-to-head record as a missing pair would allow either direction in our model. That is a modeling choice, not a claim that the pair was never compared or that one of the two alternatives truly prevailed.

A related graph-based literature asks which comparisons to collect. For example, Sz\'adoczki et al.\ \cite{anor} study incomplete comparison matrices whose observation graphs have average degree approximately three. In contrast, the cubic graph in our hardness theorem is the graph of \emph{missing} comparisons. Its complement is the observation graph, so the hardness result applies to instances in which most comparisons are already known.

\subsection{Cardinal completion and comparison design}
Harker \cite{harker} exploits the graph of observed comparisons to reduce elicitation effort in the Analytic Hierarchy Process. Boz\'oki, F\"ul\"op, and R\'onyai \cite{bfr} study optimal completions of positive reciprocal matrices under eigenvalue and logarithmic least-squares criteria. For both criteria, connectedness of the observation graph characterizes uniqueness of the optimal completion. Csat\'o, \'Agoston, and Boz\'oki \cite{cab} show that eigenvalue-based and geometric inconsistency minimization yield the same optimal filling up to matrix order four, but can disagree from order five onward. These problems choose positive numerical entries, whereas our completions choose only strict directions. In particular, the connectedness criterion does not ensure uniqueness here: the observed path $u\to v\to w$ has a connected observation graph, but both directions of $uw$ are admissible.

Ku\l akowski and Talaga \cite{talaga} adapt twelve existing inconsistency indices to incomplete pairwise comparison matrices and compare their behavior in simulations. This complements optimization over all strict completions: an index designed to summarize incomplete data is not necessarily an extremal bound on the inconsistency of a completed tournament. Meanwhile, Sz\'adoczki, Boz\'oki, and Tekile \cite{omega} propose regular and quasi-regular comparison designs with small diameter when the pairs can be chosen in advance. Their design problem precedes data collection; here the observation graph and its directions are already fixed.

\subsection{Orientation completion and tournament ranking}
Bang-Jensen, Huang, and Zhu \cite{completion} study orientation completion for prescribed classes of oriented graphs. The class of transitive tournaments gives the feasibility problem corresponding to our zero-triangle case: a topological order of the fixed arcs, if one exists, determines a transitive completion. Our threshold problem permits a positive number of violations and counts all directed triangles, rather than requiring membership in a fixed class.

A distinct strand of tournament ranking measures intransitivity by the minimum number of arc reversals needed to obtain a transitive tournament, or equivalently by the minimum number of backward arcs in a linear order. The associated feedback arc set problem is NP-hard even on tournaments \cite{fas}. In that problem all pairs are oriented and observed directions may be reversed. Here observed arcs are immutable, and the objective counts triangles, not reversals. A single arc can belong to several directed triangles, so that hardness result does not imply ours.

Bodirsky and Guzm\'an-Pro \cite{bodirsky} classify orientation and orientation-completion problems specified by a fixed finite family of forbidden tournaments. Their setting allows the underlying graph to be noncomplete and asks for the absence of every forbidden pattern. Our threshold problem instead has a complete underlying graph and allows a prescribed number of copies of the directed triangle. The forbidden-pattern dichotomy and our optimization asymmetry therefore concern different problem formulations.

Wong \cite{wong} studies tournament completions of bipartite tournaments with prescribed numbers of augmented cycles, including exactly one directed triangle. Since a bipartite tournament has no directed triangle before completion, the augmented triangle count in that setting is the total triangle count. This is direct prior work on prescribed counts for a restricted input class, rather than a complexity classification of minimizing the count for arbitrary fixed arcs.

\section{Model and counting identity}
Let $D=(V,A)$ be a finite loopless digraph containing at most one arc on each unordered pair. Let $n=|V|$, and let $G=(V,E)$ be its graph of missing pairs: $uv\in E$ if neither $u\to v$ nor $v\to u$ belongs to $A$. Write $m=|E|$. A \emph{completion} $T$ selects exactly one direction on every edge of $G$. Write $c_3(T)$ for the number of three-element vertex sets inducing a directed cycle and $d_T^+(v)$ for the outdegree of $v$.

Every three-vertex tournament is either transitive or cyclic. A transitive triple has exactly one vertex with two outgoing arcs inside the triple, whereas a cyclic triple has none. Counting transitive triples by their unique source gives
\begin{equation}\label{eq:count}
c_3(T)=\binom n3-\sum_{v\in V}\binom{d_T^+(v)}2.
\end{equation}
Thus maximizing the triangle count amounts to minimizing a separable convex function of the completed outdegrees. Minimizing the count requires maximizing the same convex function, for which the flow construction below does not apply.

\section{Maximizing the number of directed triangles}
\begin{theorem}\label{thm:max}
A tournament completion with the maximum possible number of directed triangles can be found in $O(n^2+m(n+m)\log(n+m+2))$ time. In particular, the problem is polynomial-time solvable, with a worst-case bound of $O(n^4\log n)$.
\end{theorem}
\begin{proof}
Let $a_v=d_D^+(v)$ and $r_v=d_G(v)$. If $k_v$ newly oriented edges have tail $v$, then $d_T^+(v)=a_v+k_v$. Construct a flow network with source $s$, sink $t$, a node for each original vertex, and a node $p_e$ for each missing pair $e=\{u,v\}$. All arcs have capacity one. Add $s\to p_e$, $p_e\to u$, and $p_e\to v$ at zero cost. For each $v$, add $r_v$ parallel arcs from $v$ to $t$, with respective costs $a_v,a_v+1,\ldots,a_v+r_v-1$.

In any integral flow of value $m$, each $p_e$ receives one unit and sends it to one endpoint, which becomes the tail of $e$. Conversely, every completion gives a feasible integral flow of value $m$: send one unit to the chosen tail of each missing pair and route the units arriving at each vertex to the sink. With the tails fixed, the cheapest routing uses the $k_v$ cheapest outgoing arcs of $v$, for a contribution of
\[
\sum_{i=0}^{k_v-1}(a_v+i)=\binom{a_v+k_v}{2}-\binom{a_v}{2}.
\]
The subtracted term is independent of the completion. Thus the minimum-cost integral flow of value $m$ produces a completion maximizing \eqref{eq:count}.

The network has $n+m+2$ nodes and $5m$ arcs, since $\sum_v r_v=2m$. Starting from zero flow, the successive shortest augmenting path algorithm finds an integral minimum-cost flow of value $m$ in at most $m$ augmentations \cite{flows}. The original costs are nonnegative; with shortest-path potentials the residual reduced costs remain nonnegative, so Dijkstra's algorithm with a binary heap takes $O((n+m+2)\log(n+m+2))$ time per augmentation. Listing the missing pairs and constructing the output takes $O(n^2)$ time. If $m=0$, no augmentations are needed. The worst-case bound follows from $m\leq\binom n2$.
\end{proof}

\section{Minimizing the number of directed triangles}
\begin{theorem}\label{thm:min}
Computing the minimum possible number of directed triangles in a tournament completion is NP-hard. Given $D$ and a nonnegative integer $K$ as input, deciding whether there exists a completion $T$ with $c_3(T)\le K$ is NP-complete under polynomial-time many-one reductions, even when the graph of missing pairs is cubic and all vertices have the same observed outdegree.
\end{theorem}
\begin{proof}
The decision problem belongs to NP: the missing directions form a certificate, and the triangle count can be verified using \eqref{eq:count}.

We reduce from \emph{Maximum Induced Bipartite Subgraph} on simple cubic graphs. For completeness, its hardness follows from the hardness of cubic \emph{Maximum Cut} \cite{maxcut}. In a maximum cut of a cubic graph, the edges not crossing the cut form a matching: a vertex incident with at least two noncrossing edges could be moved to the opposite side to increase the cut. Deleting one endpoint of each noncrossing edge leaves an induced bipartite graph. Conversely, if deleting $q$ vertices leaves a bipartite graph, start with its bipartition and insert the deleted vertices one at a time. On inserting a vertex, choose the side that gives the most crossing edges to vertices already present. At most three neighbors are present, so at most one new edge fails to cross. This gives a cut with at most $q$ noncrossing edges. Hence the smallest number of vertex deletions needed for bipartiteness equals the number of edges outside a maximum cut, which proves the claimed source hardness.

Now take an instance $(G,k)$ of the induced bipartite subgraph problem on a simple cubic graph, where $k$ is the target number of vertices. Let $n=|V(G)|$ and $m=|E(G)|=3n/2$. Construct $D$ by leaving exactly the edges of $G$ missing and orienting its complement. Since $n$ is even, the complement is $(n-4)$-regular of even degree. Orient its edges along an Euler tour in each nontrivial connected component. This gives every vertex the same observed outdegree $a=(n-4)/2$.

Each completion $T$ of $D$ corresponds to an orientation of $G$. Let $x_v$ be the outdegree of $v$ in that orientation, and let $S=\{v:x_v=0\text{ or }x_v=3\}$. Since $x_v\in\{0,1,2,3\}$ and $\sum_v x_v=m$, we have
\begin{align*}
\sum_v\binom{a+x_v}{2}
 &=n\binom a2+am+\sum_v\binom{x_v}{2}\\
 &=n\binom a2+(a+1)m-n+|S|.
\end{align*}
The second equality uses $\binom{x}{2}=x-\mathbf{1}_{\{1,2\}}(x)$ for $x\in\{0,1,2,3\}$. Consequently,
\begin{equation}\label{eq:offset}
c_3(T)=C-|S|,\qquad C=\binom n3-n\binom a2-(a+1)m+n.
\end{equation}

For any orientation of $G$, its pure sources ($x_v=3$) and pure sinks ($x_v=0$) give a bipartition of $G[S]$: no edge can point out of both endpoints or into both endpoints. Conversely, let $G[U]$ be bipartite with classes $P,Q$. Direct each edge incident with $P$ away from its endpoint in $P$, and each edge incident with $Q$ towards its endpoint in $Q$. There are no edges internal to either class, and both rules direct edges between the classes from $P$ to $Q$. Thus the prescriptions are compatible, and the remaining edges can be oriented arbitrarily. In the resulting orientation $U\subseteq S$. The maximum attainable $|S|$ is therefore precisely the maximum order of an induced bipartite subgraph of $G$.

By \eqref{eq:offset}, the source instance is a yes-instance if and only if $D$ admits a completion with at most $K=C-k$ directed triangles. We may restrict the source to $0\leq k\leq n$, since larger targets are trivial no-instances and smaller ones are trivial yes-instances. If $K<0$, the equivalence implies that the source instance is a no-instance. In this case output a fixed no-instance satisfying the same restrictions: take the missing graph to be $K_{3,3}$ and orient each of the two complementary triangles cyclically, with threshold zero. Each vertex then has observed outdegree one, and the observed triangles persist in every completion. The construction is polynomial, proving NP-completeness. An algorithm computing the minimum would also decide the threshold problem by comparison with $K$, proving NP-hardness of the optimization problem.
\end{proof}

\begin{proposition}
A completion with no directed triangles exists if and only if $D$ is acyclic.
\end{proposition}
\begin{proof}
If $D$ is acyclic, orient each missing pair forward in a topological order of $D$. The result is transitive and has no directed triangles. Conversely, in a tournament with no directed triangles, $u\to v$ and $v\to w$ imply $u\to w$ for distinct vertices, since $w\to u$ would close a triangle. The tournament is therefore transitive and acyclic, as is its subdigraph $D$.
\end{proof}

\section{An example}
Let $V=\{1,\ldots,10\}$ and let $D$ have the $25$ arcs listed by tail in the second column of Table~\ref{tab:example}. Then $m=\binom{10}2-25=20$ pairs are missing, so $D$ has $2^{20}=1\,048\,576$ completions. Evaluating \eqref{eq:count} for every one of them shows that the number of directed triangles ranges exactly from $4$ to $37$; the minimum is attained by $6$ completions and the maximum by $34$.

Table~\ref{tab:example} gives one extremal completion of each kind, and Figure~\ref{fig:example} draws $D$ together with these two completions. For the minimizing completion $T_{\min}$ the outdegree sequence is $(1, 4, 3, 8, 6, 2, 4, 7, 9, 1)$, so
\[
c_3(T_{\min})=\binom{10}3-\sum_v\binom{d^+_{T_{\min}}(v)}2=120-116=4 .
\]
Its four directed triangles are $1\to 10\to 6\to 1$, $2\to 6\to 3\to 2$, $2\to 7\to 3\to 2$, $3\to 10\to 6\to 3$. The first of these, $1\to 10\to 6\to 1$, consists of observed arcs only and therefore persists in every completion. For the maximizing completion $T_{\max}$ the outdegree sequence is $(4, 4, 4, 6, 5, 3, 4, 4, 6, 5)$, so
\[
c_3(T_{\max})=120-83=37 .
\]
The unconstrained maximum for ten vertices is $40$, attained exactly when five outdegrees equal $4$ and five equal $5$. It is out of reach here because vertex $4$ already has observed outdegree $6$. Thus the observed arcs alone confine the number of circular triads to the interval $[4,37]$, and both endpoints are sharp.

\begin{table}[ht]
\centering
\caption{The observed digraph $D$ and two extremal completions. Each row lists the heads of the arcs with the given tail: the observed arcs, and the arcs added in $T_{\min}$ and in $T_{\max}$, together with the resulting outdegrees.}\label{tab:example}
\begin{tabular}{c|l|lc|lc}
\hline
tail & observed heads & added in $T_{\min}$ & $d^+_{T_{\min}}$ & added in $T_{\max}$ & $d^+_{T_{\max}}$\\
\hline
1 & 10 & -- & 1 & 2, 8, 9 & 4\\
2 & 7, 10 & 1, 6 & 4 & 4, 9 & 4\\
3 & 2 & 1, 10 & 3 & 1, 8, 10 & 4\\
4 & 1, 3, 5, 6, 7, 8 & 2, 10 & 8 & -- & 6\\
5 & 1, 3, 6, 7 & 2, 10 & 6 & 2 & 5\\
6 & 1, 3 & -- & 2 & 2 & 3\\
7 & 6 & 1, 3, 10 & 4 & 1, 3, 8 & 4\\
8 & 5, 6 & 1, 2, 3, 7, 10 & 7 & 2, 9 & 4\\
9 & 3, 5, 6, 7, 10 & 1, 2, 4, 8 & 9 & 4 & 6\\
10 & 6 & -- & 1 & 4, 5, 7, 8 & 5\\
\hline
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_example.pdf}
\caption{The observed digraph $D$ of Table~\ref{tab:example} (left), the minimizing completion $T_{\min}$ (middle), and the maximizing completion $T_{\max}$ (right). Grey arcs are observed; red arcs are added by the completion.}\label{fig:example}
\end{figure}

\section{Interpretation and further questions}
The endpoints measure sensitivity to missing ordinal comparisons, rather than uncertainty about fitted ratings. For example, if the only observed arcs on three vertices are $u\to v$ and $v\to w$, then orienting the missing pair as $u\to w$ gives no directed triangle, while orienting it as $w\to u$ gives one. Even with no observed circular triad, the lower and upper endpoints can therefore differ. More generally, any common normalization by the classical $n$-vertex maximum preserves the extremal information (and reverses the endpoints if expressed as a consistency rather than an inconsistency score).

The endpoints need not describe which intermediate counts are realizable. Moreover, the hardness reduction uses a dense observation graph, so a large number of observed comparisons does not, by itself, make the lower endpoint easy to compute. By contrast, direct enumeration gives an exact algorithm in $O(2^m(n+m)+n^2)$ time when the absolute number $m$ of missing pairs is small: for each assignment, update the completed outdegrees from the observed outdegrees and evaluate \eqref{eq:count}. Natural further questions include which structural restrictions on the missing-pair graph make minimization tractable, and how weighted counts or constraints on admissible imputations change the complexity.

\end{document}